\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={How Long Must Perfectly Private Sampling Take?},
  pdfauthor={Guy Zyskind},pdfsubject={Communication complexity and computability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}

\numberwithin{equation}{section}
\newcommand{\sg}{\Sigma^1_1}
\newcommand{\pg}{\Pi^1_1}
\newcommand{\pp}{\mathbb P}

\newcommand{\one}{\mathbf 1}

\title{\bfseries\fontsize{17}{20}\selectfont How Long Must Perfectly Private Sampling Take?}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can perfect privacy force infinite expected communication even when
a finite two-party sampling task is solvable? For every positive
rational $\alpha$ we construct a strictly positive rational table
with 64 and 13 inputs and 1,372 common outputs. A private-coin
protocol terminates almost surely with bit tail $O(t^{-\alpha})$.
Every exact private protocol has message tail $\Omega(t^{-\alpha})$
on every input. Taking $\alpha=1$ answers the question affirmatively.

We also classify feasibility with arbitrary real transition
probabilities. For fixed finite alphabets it is lightface $\sg$-complete
in general, $\Sigma^0_2$-complete with a finite-mean requirement
and $\Sigma^0_3$-complete with a computable tail bound. Existence
of a hyperarithmetic tail bound is $\pg$-complete even on feasible
instances. A finite cycle of linear tests enforces the exposed points
needed to encode natural-number counters. We adapt a construction
of Peng and Wu for quantum operations to classical posterior
distributions and prescribed rational output probabilities.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a study of open problems arising from the work
on undecidability of private sampling. He requested an answer for
the original classical model, extensions that preserved the model,
and adversarial review of the constructions and proofs.

OpenAI's Codex (GPT-6) identified the related quantum results of Peng
and Wu and adapted their graph and stopping arguments. It developed
the rational linear tests, the power-law family and the classical
complexity analysis. It wrote the paper, exact computations and
Lean lemmas. Separate model passes reviewed the arguments. The
limits of the formal checks are stated in Appendix~\ref{sec:formal}.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
Consider two parties who must output the same sample from a law
depending on their private inputs. They have independent private
coins, no setup and perfect privacy against either passive party.
Can the task admit a protocol that terminates almost surely but
force every such protocol to use infinitely many bits in expectation?
The earlier undecidability result~\cite{Z} allowed unbounded depth
with small expected cost on the positive instances of its reduction.
We obtain a quantitative separation on a single finite table.

Write $T$ for the number of messages. The speaker is determined
by the history, messages have finite or countable alphabets and
termination is public. For bit cost use prefix-free encoding at
each history, with no free information through timing or silence.
One may remove deterministic steps and take a binary protocol tree.
An exact protocol has the prescribed common output on every input
pair. The joint law of either view, including tape and transcript,
and the output must be reproducible given that party's input and
the prescribed output. Local computation is unrestricted.
Throughout, a table is strictly positive and rational, and the
matrix of probabilities of each fixed output has rank one.

\begin{theorem}[Sharp tails]\label{t:power}
For every positive rational $\alpha$ there is an effectively given
table with input sizes $64,13$ and $1372$ outputs. A computable
protocol has $\pp(\text{bits}>r)\le C(1+r)^{-\alpha}$ on every
input. Every almost surely terminating exact private protocol,
even with real probabilities, has
$\pp(T>r)\ge c(1+r)^{-\alpha}$ on every input. Here $c,C>0$
depend only on the table.
\end{theorem}
In particular a positive moment of order $s$ is attainable exactly
for $s<\alpha$, by the tail sum formula. We first prove this
theorem with a five-coordinate linear test. A second construction
enforces a program with integer counters.

\begin{theorem}[Decision problems]\label{t:degrees}
Under computable many-one reductions the following existence
problems are complete for the indicated classes. The lower bounds
hold with fixed finite alphabet sizes.
\[
\begin{array}{ll}
 \text{Requirement on an almost surely terminating protocol}
   &\text{Class}\\ \hline
 \text{No additional condition} &\sg\\
 \text{Finite mean, or separately a finite exponential moment}&\Sigma^0_2\\
 \text{A computable tail bound}&\Sigma^0_3\\
 \text{A computable presentation}&\Sigma^0_3\\
 \text{A hyperarithmetic tail bound}&\pg
\end{array}
\]
The last hardness result holds even under a promise of feasibility.
Some feasible table defeats every hyperarithmetic tail bound.
Another admits a finite exponential moment but no computable
presentation.
\end{theorem}

A tail bound is a function $r(j)$ with $\pp(T>r(j))\le2^{-j}$.
The bound concerns a single protocol. A computable presentation
is a discrete protocol with computably specified finite branching,
speaker and stopping labels, and uniformly computable local
transition probabilities on all syntactic nodes. Real numbers are
given by rational approximations of prescribed absolute accuracy.
A hyperarithmetic function is one computable by effective iteration
of the Turing jump along a computable well-order. We use the
lightface analytical hierarchy. The existential quantifier in $\sg$
ranges over functions on the natural numbers with an arithmetic
predicate, and $\pg$ is its dual. In $\Sigma^0_i$ there are $i$
alternating blocks of number quantifiers beginning with an existential
block. The complexity results refer to the existence of a mathematical
protocol unless a presentation is explicitly required.

\pa{Prior work and proof idea}
The posterior representation comes from the geometry of private
computation~\cite{DP,Geom,Z,Stat}. Peng and Wu~\cite[Sections 4--9]{PW}
obtained analytic completeness and strong depth separations for
exact quantum operations with local operations and classical
communication. We use their six-coordinate construction, incidence
argument, two flags and interpretation of a branch by successive
integer choices. Their counter test uses positivity of matrices.
In the classical problem the terminal pairs have to form a finite
list with specified probabilities. We replace that test by iterated
linear inequalities on rational polytopes. For power tails a
separate recurrence tests a quadratic at an exponentially distant
integer. For arbitrary trees, two adjacent active linear inequalities
prevent a mixture from imitating a true counter. We give the
constructions and proofs, including a direct quantitative extraction
of a bounded branch from a stopping-time bound.

\section{Posterior splits and prescribed probabilities}\label{s:posterior}
Give the inputs independent uniform priors $u,v$. Each transcript
prefix imposes separate consistency conditions on the two records
of input and tape. The records therefore remain independent. The
two input posteriors form a bounded martingale, with only the
speaker's posterior changing at each message. The common answer
is determined almost surely at termination, since two conditionally
independent answers agree. For a fixed answer the conditional
transcript law depends only on the first input by one simulator,
and only on the second by the other. Positivity makes it independent
of both. Thus terminal posteriors are forced by the answer.

Conversely, a move of a posterior $p=\sum_l a_l p_l$ to $p_l$ with
prior probability $a_l$ uses message probability $a_l p_l(i)/p(i)$
on input $i$. We call this a split. The product along a path
telescopes. Given terminal pairs $(p_z,q_z)$ of prior masses
$\lambda_z$, the table is
\begin{equation}\label{e:table}
     G_z(i,j)=\lambda_z\,p_z(i)q_z(j)/(u_i v_j).
\end{equation}
At a given label the path is distributed according to prior leaf
masses normalized by $\lambda_z$, independently of the input pair.
Each party can then simulate its own tape conditional on its input
and consistency with the path. The separate tape constraints prove
the required joint simulation. For every transcript event the ratio
of its probability at any input to its prior probability, when
defined, lies between the positive minimum and finite maximum of
$G_z(i,j)/\lambda_z$. In particular, using a uniform prior in tail
bounds only changes constants.

We work in finite affine coordinates. A split tree is bounded,
moves one coordinate vector at a time with unchanged conditional
mean and stops almost surely. Its terminal list may at first
have unrestricted probabilities. Every affine function of one side
and every product of two such functions on opposite sides is a
bounded martingale. Consequently terminal equalities for these
quantities hold conditionally at every reached node. A separately
convex continuous function has nondecreasing expectation.
We use these facts also at almost surely finite stopping times,
by freezing and bounded convergence. Section~\ref{s:pad} converts
the list to prescribed masses and then to~\eqref{e:table}.

\section{A branch with a forced delay}\label{s:sink}
We recall the following construction from~\cite[Lemmas 4.1 and 9.3]{PW}.
Alice holds a marker $m$ and the even entries of $x\in\mathbb R^6$,
Bob the odd entries. Indices are taken modulo six. With $e_i$ the
coordinate vectors, take the following forty terminal pairs.
\[
\begin{array}{c|l|l}
m& x &\text{range}\\ \hline
0&e_i+v e_{i+1}-2e_{i+2}&0\le i<6,\ v=0,1\\
0&a e_i+b e_{i+1}&0\le i<6,\ a,b\in\{1/4,1\}\\
0&-e_1&\\
1&e_0-e_1&\\
1&v e_1&v=0,1
\end{array}
\]

\pa{Upper bound}
At $(m,x)=(t,t e_0)$ with $t=2^{-L}/5$ for integer $L\ge0$,
put $s=t/(1-t)$. Bob sends $x_1$ to $-1$ with probability $t$,
otherwise to $s$. At $-1$, Alice moves $(m,x_0)$ to $(1,1)$ with
probability $t$ and to $(0,0)$ otherwise. At $s$ she moves the pair
to $(1,0)$ with probability $t$ and to $(0,s)$ otherwise. At
$(1,0)$ Bob interpolates $s$ between zero and one. The only possibly
unfinished state is the marker-zero pair $s e_0+s e_1$.

At an adjacent pair $a e_i+b e_{i+1}$ with $a<1/4$ the first
owner uses the split
\[
 a(e_i+b e_{i+1}-2e_{i+2})+
 (1-a)(b e_{i+1}+g(a)e_{i+2}),\qquad g(a)=2a/(1-a).
\]
On the first branch the other owner interpolates $b$ between zero
and one. Two continuing steps send equal entries $a$ to equal
entries $g(a)$. After $j$ pairs the value is
$2^j t/(1-2^j t)$, reaching $1/4$ at $j=L$. This costs
$2L+O(1)$ binary messages.

\pa{A bound applying to all trees}
Write $E,O$ for the triples and $H_i$ for the opposing triple. Put
\[
 \begin{split}
 V&=\norm E_1\norm O_1,\qquad
 L_{i,+}=5x_{i-1}+x_{i+1},\quad L_{i,-}=x_{i-1},\\
 B&=\sum_{i,\delta=\pm1}(\delta x_i)_+
                      \big(\norm{H_i}_1-L_{i,\delta}\big)_+ .
 \end{split}
\]
The function $B$ is separately convex and vanishes when either
triple is zero. At the forty terminals $B\le2m$. For the first row
the three active linear forms are $v,3,v$ when the corresponding
entries are nonzero. In the second row they are $b,5a$. At marker
one only $e_0-e_1$ contributes, with value two. Directly on the
same list,
\begin{equation}\label{e:end}
 1+\sum_i x_i\le3\one_{\{V>0\}}+2m,\qquad
                 V>0\ \Longrightarrow\ V\ge1/16 .
\end{equation}

For any bounded split process stopped almost surely, including a
projection of a larger tree with other terminal types, put
$D=\E B_{\rm end}$. Then
\begin{equation}\label{e:step}
                     \E V_{j+1}\le5\E V_j+D .
\end{equation}
Indeed write the frozen norm as a sum of positive parts over its
entries and both signs. Multiply each by the moving norm, bounded by
$L_{i,\delta}$ plus its positive excess. The linear forms average
conditionally to their old values, at most five times the old
moving norm. The excess terms sum to at most $B_{j+1}$, whose
expectation is at most $D$ by separate Jensen. The process is
frozen after stopping.

\section{A finite graph of splits}\label{s:cut}
We formulate the incidence argument of~\cite[Section 6]{PW} for
the classical lists used below. The graph is finite and directed,
with no loops, multiple edges or pairs of opposite edges. There
is a starting vertex $i_0$. Every sink has one incoming edge.
Alice has one block per edge and a special block $h_0$ incident
only to $i_0$. Each block has a signed mass entry and a vector
of data for its destination. The masses sum to one. Write $P_h(a)$
for mass one in block $h$, data $a$ there and zeros elsewhere.
Bob has vertex coordinates $\beta$ of sum one and an odd triple
$b$. Write $\eta_i$ for a vertex basis vector. The root is
$(P_{h_0}(a_*),(\eta_{i_0},0))$.

Each ordinary vertex $i$ has a finite set of prescriptions for each
incoming block $h$. In a prescription, $a$ is the incoming data,
$s$ an optional additional parameter, and $(a,s)$ ranges over a
rational polytope. Use a fixed set of outgoing edges $f$, positive
rational weights $d_f$ summing to one and affine maps $v_f$.
The following are the only allowed terminal pairs. A polytope in
a prescription means to list the images of its vertices.
\begin{enumerate}
\item A list at $i$ has Bob at $(\eta_i,0)$ and Alice at
\begin{equation}\label{e:list}
                  2P_h(a)-\sum_f d_f P_f(v_f(a,s)).
\end{equation}
The starting block counts as incoming. A dead vertex has no lists.
\item For each edge $f=(i,j)$ put Bob at $(2\eta_i-\eta_j,0)$.
Alice has $P_f$ with data in the indicated test polytope.
\item At a sink $j$ with incoming edge $l$ put $\beta=\eta_j$.
Alice has only block $l$ with mass one. Its data $(m,x_0,x_2,x_4)$
and Bob's $b$ are the forty pairs of Section~\ref{s:sink}.
The edge test for $l$ has Alice at $D_l(t)=P_l(t,t,0,0)$ for
$0\le t\le1/5$.
\end{enumerate}
All test polytopes for ordinary destinations are specified below
as containing boxes. For a valid trajectory, Alice can split with
probability $1/2$ to~\eqref{e:list} and with probability $d_f/2$
to each $P_f(v_f)$. Bob then splits $\eta_i$ equally between the
edge test and $\eta_j$. A list or test can be interpolated to
vertices with a single further message. This constructs a tree
whenever the chosen successors remain valid and every sink can
be completed.

\begin{lemma}[Vertex cut]\label{l:cut}
Start with Bob at $(\eta_i,0)$ at an ordinary vertex and Alice
possibly random with mean $P_h(a)$ for an incoming block. Retain
the conditional continuations. Stop at termination or the first
$\beta_i\le0$, counting simultaneous events as crossings. Only
outgoing crossings occur. The lists for $h$ have total probability
$1/2$, and all other lists have probability zero.

Write $p_\lambda$ for twice the probability of prescription
$\lambda$ for $h$, and $(a_\lambda,s_\lambda)$ for its conditional
mean parameters when positive. Then $\sum p_\lambda a_\lambda=a$.
Each outgoing edge $f$ has equal test and crossing probabilities
\[
 W_f=\tfrac14\sum_{\lambda:\,f\in\lambda}p_\lambda d_{\lambda f}.
\]
Both events have the same conditional Alice mean, obtained by
averaging $P_f(v_{\lambda f}(a_\lambda,s_\lambda))$ with weights
$p_\lambda d_{\lambda f}$ normalized by $4W_f$ if $W_f>0$.
An ordinary crossing to $j$ has Bob exactly at $(\eta_j,0)$.
\end{lemma}
\begin{proof}
At all terminals each entry of Alice block $h'$ times $\beta_j$
vanishes for $j$ not incident to $h'$. Products of nonsink blocks
with $b$ vanish as well. Both identities hold at all reached
histories. Thus two nonzero vertex coordinates confine Alice to
the sole joining edge, and three are impossible.

On $f=(i,j)$ we cannot have $\beta=r\eta_i+(1-r)\eta_j$ for
$r<0$. If there were such a history, stop on first leaving this
region. There is no terminal in it. Until exit Alice is confined
to $f$, and Bob must make the exit move, keeping that block fixed.
Therefore $\beta_i\ge0$ at exit, contradicting bounded optional
stopping.

Before the vertex cut all Alice blocks are incident to $i$.
A crossing is a Bob move preserving that support, hence uses
a single joining edge. On an outgoing crossing $\beta_j=1$
by the preceding orientation constraint. On an incoming crossing
from $j$ one has $\beta_j\ge1$. The only negative contribution
to another vertex coordinate at the cut is $-1$ from an outgoing
edge test. No neighbor is both incoming and outgoing, so the
mean-zero condition on each incoming neighbor excludes all incoming
crossings. The same argument at a sink confines its future to its
own terminals, also if the initial odd triple is nonzero.

For each outgoing edge, the means of $\beta_j$ and of every product
of an Alice entry with $\beta_j$ equate the probabilities and
unnormalized Alice means at the test and crossing. A nonsink
crossing has $b=0$ by its incident edge. Each other incoming
block has initial mean mass zero and can contribute only twice
its own list probability. Thus just the lists for $h$ remain,
with probability $1/2$ by the mass of $h$. Its data give the
incoming mean identity. Comparing masses and data in each outgoing
block in~\eqref{e:list} now gives the stated formulas. At a dead
vertex the required list mass is impossible.
\end{proof}

Each use of this lemma can be conditioned on any specified finite
sequence of preceding crossings of positive probability. The event
is observable at the last cut. No condition is imposed on its
future. This distinction allows us to reason about means even if
no single history has its conditional mean as its position.

\begin{lemma}[Delay at a visit]\label{l:visit}
Suppose the cut has a sink crossing of probability $w\in[1/12,1/8]$
and conditional Alice mean $D_l(t)$. With $T$ measured from the
start of the whole tree, conditionally on this visit,
\[
                       \pp(T>r)\ge1/45-5^r t .
\]
\end{lemma}
\begin{proof}
Project to the marker and even coordinates of block $l$ and the
odd triple $b$. Stop at the cut except on its sink crossing, which
we continue to termination. Initially $V=0$ since $b=0$. All other
cut outcomes have $b=0$. On the sink event the conditional mean
marker is $t$ and the conditional mean of $\sum_i x_i$ is also $t$.
For Alice use the crossing mean and optional stopping, and for
Bob use zero initial mean and vanishing of $b$ elsewhere.
By~\eqref{e:end} the sink event with $V_{\rm end}>0$ has probability
at least $w(1-t)/3\ge1/45$. Also $D\le2wt$. Hence~\eqref{e:step}
gives $\E V_r\le wt(5^r-1)/2$. The part of the indicated event
completed within $r$ relative steps has mass at most $16\E V_r\le
5^r t$. Absolute termination by $r$ implies completion by $r$
relative steps. Subtraction proves the claim.
\end{proof}

\section{Forcing a graph with rational output probabilities}\label{s:pad}
The graph constrains terminal support. Its realizing distribution
could have irrational entries and is unavailable on negative
instances. We adapt the two flags of~\cite[Section 7]{PW} to impose
one rational distribution in both cases.

Translate the two graph roots to zero and write $(a_j,b_j)$,
$1\le j\le M$, for the translated pairs, with $M>1$. Enclose the
points on each side in rational simplices with centers zero and
vertices $A_l,B_k$ of counts $p,q$. Take the coordinate unit
vectors and minus the all-ones vector scaled by sufficiently large
integers. All barycentric coordinates $a_{jl},b_{jk}$ can thus
be made at least $1/(2p),1/(2q)$ respectively. Put $R_{lk}=1/(pq)$.
Adjoin one flag to each side, writing $[r,x]=(r,(1-r)x)$ and
$\star=[1,0]$. Set
\[
 \tau=1/(16Mpq),\qquad \rho=\tau/4,\qquad
 H_{lk}=\tau\sum_j a_{jl}b_{jk}-\rho R_{lk}.
\]
Use root $([1/2,0],[2\rho,0])$ and the following labels.
\[
\begin{array}{c|c|c|c}
\text{label}&\text{Alice}&\text{Bob}&\text{mass}\\ \hline
 M_0&\star &[1/2,0]&2\rho\\
 V_0&[0,0]&\star&\rho\\
 H_j&[0,a_j]&[0,b_j]&\tau\\
 U_k&\star &[0,B_k]&\sum_l H_{lk}\\
 S_{lk}&[1/2,A_l]&[0,B_k]&(1-4\rho)R_{lk}-2H_{lk}
\end{array}
\]
All masses are positive since $H_{lk}\ge(M-1)\tau/(4pq)>0$
and $2H_{lk}\le2M\tau=R_{lk}/8$.

\begin{lemma}\label{l:flags}
The displayed masses have the root product moments even if the
graph has no realizing tree. Any realizing graph tree extends to
this distribution with bounded additional communication. Conversely
every realization of the distribution reaches the graph root with
both flags zero at a stopping time on an event of mass at least
$\rho$, with its full continuation supported on graph terminals.
\end{lemma}
\begin{proof}
Check moments in homogeneous coordinates, adjoining a constant one
to each side. In the last three rows, $H_j$ together give coefficients
$H_{lk}+\rho R_{lk}$ on pairs of zero-flag simplex vertices.
Each $[1/2,A_l]$ is half apex and half zero-flag vertex. Thus the
$-2H_{lk}$ terms cancel both the $H_{lk}$ coefficients and the
apex contributions from $U_k$. What remains has the product
moments of mass $\rho$ at the zero-flag graph root and mass
$1-4\rho$ at $([1/2,0],[0,0])$. Combining with $M_0,V_0$ gives
the claimed moments, as can also be seen from the first splits below.

Let $\pi_j$ be the terminal probabilities of a graph tree.
Optional stopping gives $\sum_j\pi_j a_{jl}b_{jk}=R_{lk}$.
With $y_j=\tau-\rho\pi_j\ge3\tau/4$ this yields
$H_{lk}=\sum_j y_j a_{jl}b_{jk}$. Bob first splits to $[1/2,0]$
with probability $4\rho$ and $[0,0]$ otherwise. In the first case
Alice splits equally to $\star$ or $[0,0]$. The former gives $M_0$.
In the latter case Bob splits equally to $\star$ or $[0,0]$,
giving $V_0$ or the zero-flag graph root. Run the graph tree
there. This contributes $\rho\pi_j$ at $H_j$.

In the remaining branch of mass $1-4\rho$, announce $j$ with
probability $2pq\,y_j/(1-4\rho)$, leaving the remaining probability
unselected. The sum is at most $2pqM\tau/(1-4\rho)<1$.
For selected $j$ propose $a_j,b_j$ independently with probabilities
$1/p,1/q$, retaining flags $1/2,0$. The fallback barycentric
vectors $(1-a_{jl})/(p-1)$ and $(1-b_{jk})/(q-1)$ preserve
the means. On joint success, of unconditional mass $2y_j$, Alice
splits equally to zero flag with payload $a_j$ or to her apex.
At the apex Bob interpolates $b_j$ to vertices. This supplies the
missing $y_j$ at $H_j$ and all $U_k$ masses. On all unselected
or unsuccessful outcomes interpolate both payloads to vertices
at unchanged flags. Their starting barycentric product was
$(1-4\rho)R$ and the joint successes removed $2H$, proving the
last row. The number of additional messages and bits is bounded
in terms of the fixed list sizes.

For the converse denote the actual coordinates by $(\alpha,X)$
and $(\zeta,Y)$, including the payload scaling. Conditional terminal
identities and inequalities give
\[
      \alpha,\zeta\ge0,\qquad \alpha(\zeta-1/2)\le0,\qquad \zeta X=0 .
\]
A flag at zero is absorbed. At the first hit of $\alpha=0$ Alice
moves, so $\zeta\le1/2$ from the preceding positive $\alpha$.
After this hit only $V_0,H_j$ are possible, with conditional
probabilities $\zeta,1-\zeta$ for $V_0$ and the union of the $H_j$.
All $V_0$ paths have this hit with $\zeta>0$. Hence the probability
of this hit with $\zeta>0$ followed by an $H_j$ is at least $\rho$.

From such a hit with $\zeta>0$ take the first subsequent hit of
$\zeta=0$. Bob makes the move, leaving $X=0$ by the preceding
identity. After the first hit translate $X,Y$ back by adding
the original graph roots. At $V_0$ this gives the original root,
and at $H_j$ the graph terminal. On all those points the mass of
$h_0$ times each noninitial vertex coordinate and each odd entry
vanishes. At the second hit Alice's restored $h_0$ mass is one.
The product identities force Bob's restored position to be the
initial vertex with zero odd triple. Use only the event of reaching
these hits, known at the second hit. It has mass at least $\rho$
by the preceding estimate. The whole future then has both flags
zero and ends on the required graph list.
\end{proof}

For each side choose independent affine coordinates by dropping
one redundant mass or vertex entry. Center the augmented coordinates
at the root, append minus their sum, multiply by a sufficiently
small positive rational and add the uniform probability vector.
This embeds them affinely onto the sum-one hyperplane and sends
every terminal to its strict interior in the probability simplex.
Equation~\eqref{e:table} now gives the required table by the product
moments, including on negative instances. Every protocol yields a
bounded split tree under the inverse affine transformations, since
conditional posteriors are convex combinations of the terminal
posteriors. The conversion and Lemma~\ref{l:flags} therefore preserve
existence and the tail comparisons up to fixed factors and additive
overhead.

\section{A prescribed power law}\label{s:power}
\begin{proof}[Proof of Theorem~\ref{t:power}]
Write $\alpha=a/b$ for positive integers $a,b$. Put $K=12^b$,
$p_*=12^{-a}$ and $w_*=(1-4p_*)/8$. We force visits of probability
$p_*^n$ and work of order $K^n$. The choice of constants keeps
$w_*$ between $1/12$ and $1/8$.

\pa{Linear test}
Use the initialization $I(z,u,t)=(1,z,u,1,t)$ and the linear map
\[
 F(A,B,C,D,E)=((A-2B+C)/4,(B-C)/4,C/4,D/8,E/4).
\]
At each visit to the test the state must belong to
$\mathcal P=[-1,1]^5\cap\{A+D\ge E\}$. Induction gives
\begin{equation}\label{e:quad}
 F^j I(z,u,t)=4^{-j}(1-2jz+j^2u,\ z-ju,\ u,\ 2^{-j},\ t).
\end{equation}
With $L=K^n$, $z=1/L$, $u=z^2$, the first entry vanishes at $j=L$.
Membership at every step forces $t\le2^{-L}$. Conversely
$t=2^{-L}/5$ works. For $j\le L$ the fourth entry suffices.
For $j>L$ the square $(1-j/L)^2$ is at least $1/L^2\ge2^{-L}/5$.
The last inequality follows from $L^2\le5\cdot2^L$ for positive
integers, by checking through three and then using induction.
The cube constraints follow from $(1+j)^2\le4^j$.

\pa{Graph}
Use disjoint directed three-cycles $G_i,C_i$ for $i=0,1,2$,
indices modulo three, and three distinct sinks $S_i$. Add
$G_i\to C_i$ and $G_i\to S_i$. Start at $G_0$ with data $(1,1)$.
The generator and checker edge test boxes are respectively
$[0,1]^2$ and $[-1,1]^5$. The sole generator prescription for
incoming block $h$ is
\[
 2P_h(z,u)-4p_*P_g(z/K,u/K^2)
 -4w_*P_c(I(z,u,t))-4w_*D_l(t),
\]
where $g,c,l$ lead to $G_{i+1},C_i,S_i$ and
$(z,u,t)\in[0,1]^2\times[0,1/5]$. At checker vertices take
$2P_h(v)-P_f(F(v))$ on $\mathcal P$ with $f$ the next cycle edge.
All data and lists are rational.

\pa{Upper tail}
For the explicit splits of Section~\ref{s:cut} take $t=2^{-K^n}/5$
at visit $n$, starting with $n=0$. Equation~\eqref{e:quad} makes
every checker step valid. Generator advances have probability
$p_*$ and checker advances probability $1/4$. Ordinary steps cost
bounded bits and their count has geometric tail. A single sink can
cost $O(K^n)$ at visit $n$. Divide the deadline between ordinary
steps and the sink. Summing $p_*^n$ for $K^n$ above a constant
multiple of the deadline gives the required upper tail, since
$p_*=K^{-\alpha}$. All local splits here are rational and computable
by finite interpolation. The terminal probabilities $\pi_j$ used
in Lemma~\ref{l:flags} are computable reals. Truncate the geometric
ordinary steps at a known horizon and finish the finitely many
resulting sink trees. The omitted mass bounds every approximation
error. Local comparisons against independent uniform private coins
therefore terminate almost surely.

\pa{Lower tail}
Lemma~\ref{l:cut} forces the conditional generator data
$(K^{-n},K^{-2n})$ after $n$ advances and the visit probability
$p_*^n$ in the graph tree. The checker and sink means at this
visit use the very same mean $\bar t$ from the generator list.
Every finite checker sequence has positive crossing probability.
Its successive means are in $\mathcal P$ and evolve by $F$.
Thus~\eqref{e:quad} implies $\bar t\le2^{-K^n}$.
The sink crossing has probability $w_*$. By Lemmas~\ref{l:flags}
and~\ref{l:visit}, under the prior in the full protocol,
\[
           \pp(T>r)\ge \rho p_*^n(1/45-5^r 2^{-K^n}).
\]
Choose the least $n$ with $K^n\ge4r+8$. Then the parenthesis
exceeds $1/90$ and $K^n<K(4r+8)$. The comparison after
\eqref{e:table} gives both estimates separately at every input.

\pa{Sizes}
The thirteen blocks consist of four blocks of three entries
at generator destinations, six blocks of six entries
at checker destinations and three of five at sinks. Thus Alice
has $63-1$ free coordinates before the flag. Bob has $9-1+3$.
There are $32$ generator images, $240$ checker images ($40$
vertices of the clipped cube per incoming block), $210$ tests and
$120$ sink terminals. The cube count follows by taking the retained
cube vertices and intersections of the cutting plane with cube
edges. With $M=602$ and simplex sizes $63,12$, the two flags give
$2+M+12+63\cdot12=1372$ labels. The two final probability vectors
have lengths $64,13$.
\end{proof}

\section{A fixed graph for recursive trees}\label{s:program}
A tree is a prefix-closed subset of $\mathbb N^{<\mathbb N}$.
We use a fixed effective family of decidable trees $T_s$ in which
existence of an infinite branch is $\sg$-complete. Recall the
normal form~\cite{Marker,Mos}. Encode the existential function and
Skolem functions for the arithmetic quantifiers as one sequence.
On a prefix of length $n$ run the first $n$ verification tests for
$n$ steps, deferring a computation that queries beyond the prefix.
A completed rejection rules out all extensions. Every failure on
a total sequence is detected eventually. Bounded universal simulation
gives a uniform family and also embeds any uniformly decidable
tree family by testing all prefixes. A universal interpreter with
the index in its initial registers suffices.

\pa{Program}
Use a fixed finite counter program. At vertex $B$ it begins one
symbol. At $U$ it can wait, incrementing the symbol counter and
returning to $U$, or end. On end, append the symbol to the stored
prefix and run the total tree test. Failure goes to a dead vertex.
Success clears the symbol counter and returns to $B$. These are the
only nondeterministic choices. Increments, zero tests and positive
decrements suffice. For example, two stacks of nonzero digits in
a fixed base store the two sides of a Turing tape. Multiplication
and division with remainder by the base use loops transferring
units to spare counters. This requires only fixed finite control
and a fixed number of counters.

A counter $c$ is represented by $(z,u)=(2^{-c},4^{-c})$. All data
are in unit boxes. Increment acts by $(z/2,u/4)$, a positive
decrement requires $z\le1/2,u\le1/4$ and acts by $(2z,4u)$, and
a zero branch requires $z=1$. Other counters stay fixed. Include
a scalar $w\in[0,1]$. The unique transition from $B$ requires
$w=0$, chooses $t\in[0,1/5]$ and sets $w'=t$. A wait requires
$w\le1/2$ and doubles it. End resets $w$ to zero. All remaining
instructions preserve $w$.

\pa{Testing a mean counter}
For each counter initialize a triple $(A,D,E)=(u,z,1)$.
Apply $(A,D,E)\mapsto(A,D/2,E/4)$ repeatedly, requiring
$0\le A,D,E\le1$ and $2A-3D+E\ge0$ on every visit. In the initial
coordinates the inequalities are
\begin{equation}\label{e:dyadic}
               2u-3\cdot2^{-j}z+4^{-j}\ge0\qquad(j\ge0).
\end{equation}
For a true counter this expression is
$2(z-2^{-j})(z-2^{-j-1})\ge0$. If a convex combination of pairs
passing all tests has a true counter as mean, every positive
component is that counter. Indeed for $c>0$ the two slacks at
$j=c-1,c$ are zero at the mean. Both vanish on all positive
components. Their lines meet only at the true pair. At $c=0$ use
$z\le1$ and the line $j=0$. This proves extremality without a
curved constraint.

\pa{Lists}
Replace each program edge $e:i\to j$ by
$i\to R_e\to L_e\to j$ with private relays. Add a private checker
three-cycle for each $e$ with an entrance from $R_e$, and one sink
edge from the relay for the unique instruction out of $B$. The
graph has no reverse, repeated or loop edges. Add $h_0$ at $B$,
with initial program data and $w=0$. Ordinary edge tests use the
whole unit box for their data. For each incoming block use
\eqref{e:list} as follows.
\begin{enumerate}
\item At a program vertex use one prescription per instruction,
with its pre-update guard and the single successor $R_e$.
Transmit the pre-update data, including the additional parameter
$t$ only out of $B$. A dead vertex has no prescription.
\item At $R_e$ use the same guard, with equal weights on its
$d$ successors. Send updated data to $L_e$ and the stack of
pre-update triples $(u,z,1)$ to the checker. At the instruction
out of $B$ the third destination is the sink with $D_l(t)$.
Thus $d$ is two or three.
\item At $L_e$ pass the updated data unchanged on the unit box.
Each checker list applies the triple update on the product of
the test polytopes.
\end{enumerate}
The entire graph, its polytopes and their numbers of vertices are
fixed. The tree index changes only the initial counter data and
the subsequent rational translation and encoding.

\begin{lemma}\label{l:branch}
The table from this graph is feasible if and only if $T_s$ has a
branch. On a positive sequence of ordinary crossings, all counter
means follow the actual program.
\end{lemma}
\begin{proof}
Use Lemma~\ref{l:flags} and condition on its two hits. By
Lemma~\ref{l:cut} at a program vertex the incoming mean is a
mixture of the pre-update means for the chosen instructions with
weights $p_e$. The crossing to $R_e$ has probability $p_e/4$.
At $R_e$ every successor has probability $1/(4d)$ and receives
the corresponding affine image of the same pre-update mean. Each
finite checker path has positive probability. Its means enforce
all of~\eqref{e:dyadic}. Extremality at every true counter forces
the correct value for every positive instruction. Zero and positive
branches are therefore forced and $L_e$ transmits the correct
updates. A dead vertex cannot be reached.

At the relay out of $B$ the sink crossing has probability $1/12$.
The mean $\bar t$ must be positive by Lemma~\ref{l:visit}, since
otherwise the conditional tail would never tend to zero. At $U$
choose end whenever its crossing has positive probability.
Otherwise wait has full instruction weight, doubling the positive
mean $w$. This cannot continue forever. End resets $w$, and the
total deterministic verification must accept and return to $B$.
Repeating constructs an infinite branch. Only its finite crossing
prefixes are required to have positive probability.

Conversely, on a fixed branch with next symbol $k$ choose
$t=2^{-k}/5$ at $B$, wait $k$ times, then end. These choices
satisfy every guard. Use the explicit graph splits and the sink
tree in Section~\ref{s:sink}. The probability of a further ordinary
crossing is at most $1/4$ per step, and every selected sink is
finite. Almost-sure termination follows. Apply Lemma~\ref{l:flags}.
\end{proof}

\section{Schedules and effective protocols}\label{s:effective}
We prove two equivalences for this reduction. The first is the
classical stopping-time counterpart of~\cite[Lemma 8.2]{PW}. The
availability of a tail bound on the exact tree allows a direct
estimate of the next symbol from the mass of the current event.

\begin{lemma}\label{l:schedule}
Relative to any oracle, the table admits a protocol with a tail
bound computable in the oracle if and only if its tree has a
branch bounded coordinatewise by a function computable in that
oracle.
\end{lemma}
\begin{proof}
If a function bounds the branch, then on the first $n$ ordinary
steps the sink work is bounded by twice the maximum of the first
$n+1$ symbol bounds plus a constant. Ordinary work is $O(n+1)$
bits, including the fixed overhead. The probability of continuing
$n$ steps is at most $4^{-n}$. This gives the required schedule
without requiring the branch itself to be computable.

Conversely let $r(j)$ be a schedule. Track a positive marked event
of entry at $B$ with known rational lower bound $v$ on its
unconditional probability, starting with $\rho$. Upon reaching
$R_e$ out of $B$ the bound is $v/4$. Choose $j$ with
$2^{-j}<v/360$. Lemma~\ref{l:visit} gives
\[
       2^{-j}\ge(v/4)(1/45-5^{r(j)}\bar t)
       \quad\Longrightarrow\quad
       \bar t\ge d:=1/(90\cdot 5^{r(j)}).
\]
The inequality is automatic if the parenthesis is negative.
Pass through $L_e$ to $U$, retaining the mean $w\ge d$. If the
instruction weight of end is at least $d/4$, choose end.
Otherwise choose wait. Its pre-update mean is at least
$w-d/4\ge3w/4$, since the end component has value at most one
and the wait weight is at most one. The next mean is at least
$3w/2$. Thus the number of waits is bounded by a computable
integer $D$ with $(3/2)^D d>1$.

Every chosen instruction has weight at least $d/4$ and each
deterministic one has weight one. A complete instruction through
its two relays has crossing probability at least its weight
divided by $4\cdot12\cdot4$. A lower bound for the next visit mass
is therefore effective from $v,d$ and an upper bound on the number
of instructions through the next return. The latter is obtained by
running the total verifier on the finitely many candidate prefixes
allowed by all bounds so far, counting also the bounded waits and
reset work. Rejections can be counted up to the dead vertex.
Using the maximum over these prefixes needs no knowledge of the
particular choices. Iterate to get an oracle-computable function
bounding the successive symbols of some branch.
\end{proof}

\begin{lemma}\label{l:present}
The table admits a computable presentation exactly when the tree
has a computable branch.
\end{lemma}
\begin{proof}
The explicit construction on a computable branch has computable
transitions, including the flag correction by truncation as in
Section~\ref{s:power}. Use finite decision trees for the rational
splits, omitting zero weights decidably at the graph nodes.
The flag probabilities use computable reals only in a finite
set of choices, whose positive support can be fixed.

Conversely, hardwire one positive finite history at the second
hit in Lemma~\ref{l:flags}. Such a history exists by countability.
Below it positive-mass finite histories are enumerable and
posteriors are computable there by normalizing their input
likelihoods. To avoid testing equality of computable reals we
use the crossing recognition argument of~\cite[Lemma 7.5]{PW}.
For an ordinary vertex word $i_0,\ldots,i_l$ enumerate windows
\[
           0=n_0<n_1\le m_1<n_2\le m_2<\cdots<n_l\le m_l .
\]
Require $\beta_{i_a}>0$ from $n_a$ through $n_{a+1}-1$ for $a<l$
and from $n_l$ through $m_l$ for the last vertex. At each $m_a$,
$a\ge1$, require a nonzero Alice block not incident to $i_{a-1}$.
These are strict tests on finite histories.

If they pass, the old coordinate could not have crossed before
$n_a$ and must be zero by $m_a$ by incidence. The positive new
coordinate throughout the window forces exactly the specified
crossing by Lemma~\ref{l:cut}. Conversely, take actual crossing
times for the $n_a$. After each arrival Alice is confined to the
edge just crossed. Before the next crossing she must use a
different edge while the current vertex coordinate is positive.
If there is no next crossing, an ordinary list or outgoing test
at this vertex uses such an edge by termination. No other edge
joins the same two vertices. These observations give the required
$m_a$, including at the last arrival. Thus positive probability
of a finite ordinary word is semidecidable.

Search in parallel over extensions through the next complete symbol
and return to $B$. One succeeds by Lemma~\ref{l:branch}. It is
essential to keep the whole event of that word, rather than a
particular witnessing continuation. Repeating the search on
extensions of the word computes a branch.
\end{proof}

For example, take the recursive binary tree of strings $s$ such
that if machine $i<|s|$ on input $i$ returns a bit within $|s|$
steps then $s(i)$ is the opposite bit. An infinite branch exists
by choosing the opposite of every eventual bit, but diagonalization
excludes any computable branch. All symbols are bounded by one,
so the geometric upper bound gives a finite exponential moment
for some protocol. Lemma~\ref{l:present} excludes computable
presentations, as in the quantum example of~\cite[Section 9]{PW}.

\section{Decision complexity}
The following compactness argument handles unbounded real
transition probabilities without any effectiveness assumption
on a protocol. We use integer cost functions to keep every
finite feasibility test algebraic.

\begin{lemma}\label{l:compact}
For any nondecreasing unbounded $g:\mathbb N\to\mathbb N$ and integer
$K$, existence of an exact private protocol with $\E g(T)\le K$
is equivalent to feasibility of a sequence of finite semialgebraic
systems, the $n$th computable from the table, $K$ and $g(0),\ldots,g(n)$.
\end{lemma}
\begin{proof}
At each node retain the posterior pair, a vector of eventual
label probabilities and the conditional expected cost. The child
vectors have this parent vector as their mean. At leaves impose
the specified posterior pair and unit label vector for the
output, and cost $g(\text{depth})$. At open nodes the cost is at
least $g(\text{depth})$. At the root prescribe uniform priors, the
given label distribution under them and cost at most $K$.

One plus the dimension of these vectors is a uniform arity bound
for testing any finite horizon. The conditional child vector on a
positive subtree is integrable. Its mean is in the convex hull of
the actual positive-mass child vectors. Indeed it lies in the closed
convex hull. A supporting hyperplane at a relative boundary mean
contains every child by nonnegativity of the slack. Reduce affine
dimension until reaching relative interior, which belongs to the
convex hull itself. Carathéodory's theorem now suffices. Apply
recursively to finite depth keeping the frozen coordinate at every
split. This handles countable original alphabets. For binary trees
one can simply retain arity two.

Store all vectors multiplied by node mass, including the cost,
which is then bounded by $K$. Stored posterior and label vectors
are nonnegative and each sums to the mass. Child masses and stored
data sum to those of the parent at each open internal node. Impose
the frozen coordinate by cross multiplication of the two masses
and the stored posteriors. Pad descendants of syntactic leaves by zeros. At open positions
permit zero masses without requiring the stored cost to vanish.
Cost leaking to a zero-mass position can only
decrease the cost charged to actual leaves. There are finitely many
discrete choices of speaker, stopping and label at each node.
These constraints through depth $n$, with the lower cost bound
on the open frontier, are compact and semialgebraic. Rational
real-closed-field feasibility is decidable.

If all horizons are feasible, compactness gives an infinite
consistent assignment by taking successive subsequences on every
finite prefix. Running mass at depth $n$ is at most $K/g(n)$
once $g(n)>0$, hence vanishes. The stored label probabilities
therefore yield exactly the terminal masses. The actual leaf cost
is at most $K$ by finite truncation. Dividing by positive node
masses gives the desired splits. Section~\ref{s:posterior}
implements the protocol.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:degrees}]
A countable split tree, with transition probabilities and posteriors
represented by real Cauchy names, can be coded by a single sequence
of integers. The split equations, terminal conditions, prescribed
leaf masses and convergence of the running mass to zero are
arithmetic conditions on this sequence, using finite partial sums.
This gives the $\sg$ upper bound. Lemma~\ref{l:branch} gives hardness.

For finite mean use $g(n)=n$ in Lemma~\ref{l:compact}, and quantify
over $K$ before the universal horizon. For some finite exponential
moment take $g(n)=2^{\lfloor n/d\rfloor}$ and also quantify over
positive integers $d$. These are $\Sigma^0_2$ upper bounds. For
hardness use a predicate $\exists a\,\forall j\,R(s,a,j)$ with
decidable $R$. The tree guesses $a$ in its first symbol, uses
zeros thereafter and verifies the first finitely many tests at
each length, increasing to all tests. A branch, when it exists,
has bounded symbols, yielding a finite exponential moment. A
negative instance has no protocol. The same argument works for
any fixed positive rational moment with the integer ceiling of
the corresponding cost, and for a stretched exponential moment
$\E\exp(cT^\theta)<\infty$ for some $c>0$ and fixed rational
$0<\theta\le1$, using $2^{\lfloor n^\theta/d\rfloor}$.

Existence of a computable tail bound is equivalent to existence
of a computable nondecreasing unbounded integer $g$ and $K$ as in
the lemma. Take a strictly increasing majorant of the deadlines
and count those strictly less than $T$. The expected count is
at most $\sum_j 2^{-j}$. Conversely search for $n$ with
$g(n)>2^jK$ and apply Markov's inequality. Quantifying over an
index for $g$ and $K$ gives a $\Sigma^0_3$ test. For each $n$
require a finite computation of an initial segment through at
least $n$ witnessing growth to at least $n$, monotonicity and
the finite horizon test at $n$.

A computable presentation also has a $\Sigma^0_3$ existence test.
After choosing an index, totality with the prescribed approximation
accuracy and validity of the local probabilities are $\Pi^0_2$
conditions, using consistent rational Cauchy names. For each input
pair require finite-depth stopped masses for each label to
approach its target from below to arbitrary precision. Upper
bounds on all finite partial masses and these lower approximations
give exactness and termination. At each leaf the input likelihoods
must be proportional to the target label probabilities. These are
closed equalities on computable reals and suffice for privacy by
Section~\ref{s:posterior}. For hardness of both $\Sigma^0_3$ cases
take $\exists a\,\forall j\,\exists k\,R(s,a,j,k)$. A branch names
$a$ then successive witnesses $k$, checked at each step. For a
good $a$ the least witnesses can be computed by search. Otherwise
there is no branch. Apply Lemmas~\ref{l:schedule}
and~\ref{l:present}.

Finally the cost test for schedules relativizes. Existence of a
hyperarithmetic schedule is existential quantification over a
hyperarithmetic function in an arithmetic predicate, hence $\pg$
by Kleene's quantification theorem~\cite[Theorem 3H.1]{Mos}.
A recursive tree with a hyperarithmetically bounded branch has a
hyperarithmetic branch. Restrict to the bounded tree and use one
jump of the bound to decide whether extensions exist at every
finite level. Finite branching makes this sufficient, and one more
jump preserves hyperarithmeticity. By Lemma~\ref{l:schedule} the
schedule question on the reduction is therefore exactly existence
of a hyperarithmetic branch. By Spector--Gandy
\cite[Theorem 3H.2]{Mos}, any $\pg$ predicate can be written as
existence of a hyperarithmetic witness for an arithmetic test.
Encoding the finitely many Skolem functions for that test preserves
hyperarithmeticity by finite jumps and least-witness search. The
bounded simulation in Section~\ref{s:program} then gives the
required recursive trees. For hardness on feasible instances take
the disjoint union under different first symbols with a fixed
recursive ill-founded tree having no hyperarithmetic branch
\cite[Lemma 7.18]{Marker}. Using that tree alone gives the claimed
example beyond every hyperarithmetic schedule.
\end{proof}

\section{Distinct stretched exponential requirements}
For completeness we transfer the growth separation of
\cite[Proposition 9.4]{PW} to this classical construction. The
decision degrees for the different stretched moments coincide.
The classes of tables do not.

\begin{theorem}
For each rational $0<\theta<1$ some table admits a computable
protocol with $\E\exp(cT^\theta)<\infty$ for some $c>0$,
while every protocol has $\E\exp(cT^\gamma)=\infty$ for every
$\gamma>\theta$ and $c>0$. Alphabet sizes can be fixed throughout.
\end{theorem}
\begin{proof}
Write $\theta=u/v$. Use the program of Section~\ref{s:program}
with a specialized verifier forcing the unique sequence
$b_0=1$, $b_{i+1}=\lceil vb_i/u\rceil$, $k_i=2^{b_i}$, with
symbols $k_i$. Keep $u,v$ as initial counters. Verify each claimed
symbol by successive doubling from one and compare by simultaneous
decrements. Transfers to spare counters cost a geometric sum of
$O(k_i)$ steps. Repeated addition and division with remainder
update the exponent in $O_{u,v}(1+b_i)$ steps. This is a fixed
program retaining the stage data. The number $\ell_i$ of ordinary
edges before stage $i\ge1$ satisfies
\[
        k_{i-1}\le\ell_i=O_{u,v}(k_{i-1}),\qquad
        k_{i-1}\le k_i^\theta<2^\theta k_{i-1}.
\]
Here $k_i\ge2k_{i-1}$. In the explicit tree a visit has mass at
most $4^{-\ell_i}$. Ordinary steps, including any later checker
continuation, have a geometric tail in total count. Sink work
on entry at stage $i$ is at most $2k_i+O(1)$. Summing over $i$
gives a finite stretched moment for small $c$ for the sink work.
The total cost has such a moment by subadditivity of $x^\theta$
and Cauchy--Schwarz, decreasing $c$ if necessary.

For the converse, write $M_i$ for the unconditional marked
probability of reaching the relay out of $B$ at stage $i$ along
the prescribed word, and $t_i$ for its mean parameter. Initially
$M_0\ge\rho/4$. Given $M_i>0$, Lemma~\ref{l:visit} implies
$t_i>0$. Every one of the first $k_i$ waits is forced because
an earlier end would reject. The mean at the next $U$ is
$2^{k_i}t_i$. A further wait could receive positive instruction
weight, but its conditional scalar mean must be zero. Otherwise
the doubling argument of Lemma~\ref{l:branch} forces a later
positive end, which would reject. Thus, writing $p_i$ for the
end weight at this visit,
\[
                 0<2^{k_i}t_i\le p_i,\qquad
                 M_{i+1}\ge M_i p_i\,12^{-(\ell_{i+1}-\ell_i)} .
\]
Indeed every other edge in the prescribed sequence crosses
with probability at least $1/12$. This proves positivity
inductively and accounts for an arbitrarily small end weight.

Use natural logarithms here and put $H_i=-\ln M_i$ and
$L_i=-\ln t_i$. As $\ell_{i+1}-\ell_i=O_{u,v}(k_i)$, we get
\[
 k_i\ln2+\ln(1/p_i)\le L_i,\qquad H_{i+1}\le H_i+C_1L_i .
\]
At $r_i=\lfloor L_i/(2\ln 5)\rfloor$ Lemma~\ref{l:visit}
implies $\pp(T>r_i)\ge M_i/90$ for large $i$. If
$\E\exp(cT^\gamma)=K'<\infty$ for $\theta<\gamma\le1$, then
$c r_i^\gamma\le H_i+\ln(90K')$. Hence
$L_i\le C_2(1+H_i)^{1/\gamma}$ and
$1+H_{i+1}\le C_3(1+H_i)^{1/\gamma}$. Iteration gives
$\ln(1+H_i)=O(\gamma^{-i})$ when $\gamma<1$, or $O(i)$ at one.
But $L_i\ge k_i\ln 2$ implies
$\ln(1+H_i)\ge\gamma\ln k_i-O(1)\ge
\gamma(\ln2)\theta^{-i}-O(1)$, a contradiction.
A larger exponent would imply the case $\gamma=1$.
\end{proof}

\appendix
\section{Scope of formal verification}\label{sec:formal}
The file \code{checks/Delay.lean} uses Lean 4.36.0 with Mathlib's
finite nonnegative sums, order results and algebraic tactics.
In namespace \code{Delay}, \code{advance} and \code{trajectory}
prove~\eqref{e:quad} by induction, and \code{forced} proves the
upper bound on $t$ given $Lz=1$, $u=z^2$ and the half-space
inequality at every iterate. The lemmas \code{same\_mean} and
\code{cross\_mass} check the equal-weight generator at
$p_*=1/12$. The lemma \code{pair\_growth} verifies the two scalar
split identities given $a<1/4$.

Theorems \code{growth} and \code{conditional\_tail} use the
recurrence with additive term $t/6$, initial value zero and,
for the latter, the mass bounds in Lemma~\ref{l:visit} with
$w=1/12$ and $t\ge0$. Theorem \code{deadline} proves the
$1/256$ bound given $L\ge4r+8$.
Theorems \code{counter}, \code{extreme} and \code{mean\_zero}
verify nonnegative slack outside the open interval between two
adjacent dyadics, uniqueness at two active lines for positive
spacing, and vanishing of positively weighted nonnegative terms
in a zero sum. The incidence and stopping arguments, table
encoding, general weights, computability and complexity results
are written proofs. The separate rational computations check
finite lists and examples.
\end{document}